\documentclass[11pt,a4paper]{amsart}
\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=30mm,top=28mm,bottom=29mm,headsep=7mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{xcolor,needspace}
\usepackage[expansion=false]{microtype}
\definecolor{ink}{RGB}{21,63,92}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink,
            bookmarksnumbered=true,bookmarksopen=true,bookmarksopenlevel=0]{hyperref}
\usepackage{orcidlink}
\hypersetup{pdftitle={A counterexample to Liouville rigidity for fully nonlinear elliptic equations in dimension three},
 pdfauthor={Enrico Caneti},
 pdfsubject={Nonquadratic real analytic entire solutions with bounded Hessian},
 pdfkeywords={fully nonlinear elliptic equations, Liouville theorem, bounded Hessian, analyticity}}
\allowdisplaybreaks[1]
\numberwithin{equation}{section}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\TT}{\mathbb T^n}
\newcommand{\Sph}{\mathbb S^2}
\newcommand{\sM}{\mathcal M}
\newcommand{\cH}{\mathcal H}
\newcommand{\X}{\mathcal X}
\newcommand{\Y}{\mathcal Y}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\eps}{\varepsilon}
\newcommand{\norm}[1]{\left\lVert #1\right\rVert}
\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\Sym}{Sym}
\DeclareMathOperator{\supp}{supp}
\DeclareMathOperator{\diver}{div}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\title[Liouville rigidity in dimension three]
{A counterexample to Liouville rigidity for fully nonlinear elliptic equations in dimension three}
\author[Enrico Caneti]{Enrico Caneti\,\orcidlink{0009-0001-2651-6190}}
\address{Dipartimento di Matematica, Università di Bologna,
Piazza di Porta San Donato 5, 40126 Bologna, Italy}
\email{enrico.caneti2@unibo.it}
\date{December 26, 2026, revised December 27, 2026}
\begin{document}
\begin{abstract}
We construct a real analytic solution \(u\) of a uniformly elliptic
equation \(F(D^2u)=0\) in \(\R^3\) whose Hessian is bounded and
nonconstant. Three is the smallest possible dimension. We can
take \(F\) rational without real poles or require it to extend
holomorphically to all complex symmetric matrices. In either case
the equation also admits a solution \(v\) with Lipschitz gradient
and an isolated singularity. We obtain \(v\) by perturbing the
profile reported by Chu, Jin, Mooney and Xiong together with its
equation, preserving all its dilation factors and introducing no
others. Varying a forcing term determined by \(v\) on a flat torus
gives smooth solutions with bounded second derivatives and arbitrarily
large third derivatives. Rescaling these solutions gives \(u\).
\end{abstract}
\maketitle

\section{Introduction}\label{sec:intro}

Suppose that \(u\) is harmonic on \(\R^n\) and has bounded Hessian.
Each \(u_{ij}\) is then a bounded harmonic function, hence constant.
How much of this argument survives for a smooth solution of
\begin{equation}\label{eq:pde}
                   F(D^2u)=0\qquad\text{in }\R^n
\end{equation}
when \(F\) is smooth and uniformly elliptic?
Write \(A(x)=DF(D^2u(x))\) and \(A:B=\tr(AB)\) for symmetric
matrices. Differentiating once and then a second time gives
\[
 A:D^2u_i=0,\qquad
 A:D^2u_{ij}=-D^2F(D^2u)[D^2u_i,D^2u_j].
\]
The first equation is homogeneous, but \(u_i\) may grow linearly.
The bounded functions \(u_{ij}\) solve the second equation, whose
right hand side can have either sign even when \(i=j\).

Mooney~\cite[Section 2, after (4)]{M} asked whether a bounded
Hessian must nevertheless be constant in dimensions three and four.
For the formulation with both \(F\) and \(u\) smooth, see also
Problem~452 in~\cite{AIM}. In the plane the answer is yes by
Nirenberg's theorem~\cite{N}. In dimension four a counterexample
was given in~\cite{C}. We show that the Hessian can already be
nonconstant in dimension three, even when both \(F\) and \(u\)
are real analytic.

Write \(\Sym(n)\) for the real symmetric matrices of order \(n\).
We use \(|X|^2=X:X\) and Euclidean norms on derivative tensors.
Our convention for uniform ellipticity is
\begin{equation}\label{eq:ell}
 \lambda\tr P\le F(X+P)-F(X)\le\Lambda\tr P
 \qquad(X\in\Sym(n),\ P\ge0)
\end{equation}
for some \(0<\lambda\le\Lambda<\infty\). For \(F\in C^1\) this is
equivalent to \(\lambda I\le DF\le\Lambda I\). Indeed, take
\(P=s\xi\otimes\xi\), divide by \(s>0\) and let \(s\downarrow0\).
Conversely, integrate \(DF(X+tP):P\) from \(t=0\) to \(t=1\).

Throughout the paper an \emph{entire} solution is one defined on all
of \(\R^n\). We allow quadratic polynomials to have degree less than
two. A quadratic expansion at zero means \(v(x)=P(x)+o(|x|^2)\) for
such a polynomial \(P\).

\Needspace{20\baselineskip}
\begin{theorem}\label{th:main}
There exist a uniformly elliptic rational function
\(F:\Sym(3)\to\R\) without real poles and a real analytic function
\(u:\R^3\to\R\) such that
\begin{align}
 F(0)&=0,\qquad F(D^2u)=0\quad\text{in }\R^3,\qquad
                   \sup_{\R^3}|D^2u|<\infty,\label{eq:main}\\
 u(0)&=0,\qquad Du(0)=0,\qquad
 |D^3u(0)|=\sup_{\R^3}|D^3u|=1.\label{eq:normal}
\end{align}
Every derivative of \(u\) of order at least two is bounded.

The same equation admits a viscosity solution \(v\) on \(\R^3\)
with globally Lipschitz gradient, real analytic off zero and without
a quadratic expansion at zero. For some \(0<\rho<1\), its positive
dilation factors are exactly
\begin{equation}\label{eq:scales}
 \{s>0:v(sx)=s^2v(x)\ \text{for all }x\in\R^3\}
     =\{\rho^k:k\in\mathbb Z\}.
\end{equation}
All these conclusions also hold if, in place of rationality, we
require \(F\) to extend holomorphically to all complex symmetric
matrices.
\end{theorem}

By \eqref{eq:normal}, \(u\) is nonquadratic. In both constructions,
with \(\Pi X=X-\tfrac13(\tr X)I\), we have
\begin{equation}\label{eq:introtrace}
 F(X)=\tr X+p(\Pi X)-p(0),\qquad F(X+sI)=F(X)+3s .
\end{equation}
Here \(p\) is a finite linear combination of translates and dilates
of \((1+|Y|^2)^{-4}\) in the rational case and of \(e^{-|Y|^2}\)
in the holomorphic case.

\subsection{The two solutions}
What do the two solutions look like on small balls about
the origin? Taylor's formula and \eqref{eq:normal}--\eqref{eq:scales}
give, for fixed \(x\),
\[
 \frac{u(\rho^k x)}{\rho^{2k}}\longrightarrow
       \tfrac12 x^TD^2u(0)x,\qquad
 \frac{v(\rho^k x)}{\rho^{2k}}=v(x)\qquad(k\to\infty).
\]
In particular, once we know that \(D^2v\) takes two different
values off zero, the second identity precludes a quadratic
expansion. Indeed, \(v(0)=0\) and \(Dv(0)=0\) by scaling, so such
an expansion would give
\begin{equation}\label{eq:scalingtest}
 v(x)-\tfrac12x^TBx
 =\rho^{-2k}\big(v(\rho^k x)-\tfrac12(\rho^k x)^TB(\rho^k x)\big)
 \longrightarrow0
\end{equation}
for every fixed \(x\). This would make \(v\) quadratic everywhere.

Why use a discrete set of scales? In dimension five the example
of Nadirashvili, Tkachev and Vl\u{a}du\c{t}~\cite{NTV} is homogeneous
of degree two. In dimension three, if a smooth solution off zero
satisfies \(v(rx)=r^2v(x)\) for all \(r>0\), each derivative
\(w=v_i\) satisfies
\[
 w(rx)=r w(x),\qquad DF(D^2v):D^2w=0,\qquad
 D^2w(r\omega)=r^{-1}D^2w(\omega).
\]
In particular,
\[
 \int_{B_1}|D^2w|^2
  =\int_0^1r^2r^{-2}\,\dd r\int_{\Sph}|D^2w(\omega)|^2\,\dd\omega<\infty .
\]
The bounds \(w=O(|x|)\), \(Dw=O(1)\) make the boundary terms in
integration by parts over \(B_1\setminus B_\eps\) at most
\(O(\eps^2)\) on the inner sphere. Hence \(w\in W^{2,2}_{\rm loc}\),
and Han, Nadirashvili and Yuan~\cite[Theorem 1.1]{HNY} imply
that \(w\) is linear. Applying this to each \(i\) gives a quadratic
\(v\).

The three-dimensional profile \(v_s\) reported by Chu, Jin, Mooney
and Xiong~\cite[Theorem 1.2]{CJMX} satisfies \eqref{eq:scales}.
It is analytic off zero and solves \(F_s(D^2v_s)=0\) for a
smooth uniformly elliptic \(F_s\). Its gradient is globally Lipschitz, yet it has no quadratic
expansion at zero. Thus rigidity already fails in the class of
entire viscosity solutions with Lipschitz gradient that occurs in
Huang's regularity theorem~\cite{Huang}. To answer the question
for smooth solutions we still have to produce \(u\).

\subsection*{Methodology and use of AI}
We perturb the singular profile and its equation together, then
rescale smooth periodic solutions. The author used \mbox{OpenAI}'s
ChatGPT (GPT-6) to help check calculations during revision and
to prepare the \LaTeX{} source.

\subsection{From the singular solution to the analytic one}
Rescaling \(v\) at the origin along the scales in \eqref{eq:scales}
just gives \(v\) back. We rescale smooth solutions of a family of
periodic equations instead. Cut off \(v\) in the unit ball, keeping
it unchanged near zero, and extend the result \(w\) periodically.
Set \(f=F(D^2w)-w\) off zero. Near zero \(f=-v\), so \(f\) extends
to a \(C^{1,1}\) function. With smooth mollifications \(f_m\) we
consider
\[
 F(D^2z)-z=t f_m,\qquad 0\le t\le1.
\]
The term \(-z\) serves two purposes. It gives comparison with \(w\)
at \(t=1\), and it supplies the positive term \(2|H|^2\) in the
following estimate at a maximum of \(|H|^2\), where \(H=D^2z\),
\[
 0\ge DF(H):D^2|H|^2
 \ge 2(\lambda-|H|\norm{D^2F(H)})|DH|^2
       +2|H|^2-2|H|\norm{D^2f}_\infty .
\]
The maximum principle gives \(\norm z_\infty\le\norm f_\infty\).
Hence \(|\tr H|\le 2\norm f_\infty+2\norm p_\infty\) by
\eqref{eq:introtrace}. For either kernel, \(|H|\norm{D^2F(H)}\to0\)
as \(|H|\to\infty\) with bounded trace. The displayed inequality
therefore bounds the Hessian uniformly along the path.

If the third derivatives were also bounded, we could continue
from \(z=0\) to \(t=1\) for every \(m\). The endpoint solutions
would satisfy \(\norm{z_m-w}_\infty\le\norm{f_m-f}_\infty\to0\)
and have a subsequence converging in \(C^2\). This would make
\(w\), and hence \(v\), twice differentiable at zero. We thus
find smooth solutions with \(M_j=\max|D^3z_j|\to\infty\). At a
maximizing point \(x_j\) we rescale so that
\[
 D^2U_j(y)=D^2z_j(x_j+y/M_j),\qquad
 |D^3U_j(0)|=M_j^{-1}|D^3z_j(x_j)|=1 .
\]
The limit satisfies \(F(D^2U)=c\) and \(|D^3U(0)|=1\).
The trace identity now lets us remove \(c\). For
\(u(x)=U(x)-c|x|^2/6\),
\[
 F(D^2u)=F(D^2U-\tfrac c3I)=c-c=0,\qquad D^3u=D^3U .
\]

\subsection{Relation with the four-dimensional example}
Restricting a solution \(U\) in four dimensions to \(w(x)=U(x,0)\)
leaves the normal derivatives in the equation,
\[
 0=F_4\!\begin{pmatrix}
 D^2w(x)&D_x\partial_4U(x,0)\\
 \big(D_x\partial_4U(x,0)\big)^T&\partial_{44}U(x,0)
 \end{pmatrix}.
\]
Indeed \(U\) and \(U+x_4\,a\cdot x+\tfrac12 b x_4^2\) have the same
restriction, while the last columns of their Hessians differ by
\((a,b)\).

The transfer theorem in~\cite[Theorem 3.1]{C} works in any
dimension. Once the equation of \(v_s\) has been modified away
from its Hessian image, that theorem and the estimate of Caffarelli
and Yuan~\cite[Theorem 2]{CY} already give a smooth counterexample
in dimension three. The periodic proof in Section~\ref{sec:periodic}
avoids the boundary estimate of Silvestre and Sirakov~\cite[Theorem 1.3]{SS}
used in the Dirichlet argument.

There is a further difficulty in passing to an analytic equation.
If
\(\Delta v_s+g_0(\Pi D^2v_s)=0\), replacing \(g_0\) by \(p\)
leaves the error
\[
 \Delta v_s+p(\Pi D^2v_s)=(p-g_0)(\Pi D^2v_s).
\]
Following Kim~\cite[Proposition 6.1]{K}, we vary the profile
and the equation together. Sections~\ref{sec:graph}--\ref{sec:profile}
carry this out directly on the five-dimensional space of trace-free
matrices. Section~\ref{sec:scale} treats the dimension threshold
and the behavior of \(u\) at infinity.

Appendix~\ref{sec:comparison} gives the details of the alternative
Dirichlet proof. In particular we show how to apply Kim's
four-dimensional result to a block matrix built from the
three-dimensional profile. The resulting rational equation has a
holomorphic defining function with exactly the same real zero set.
We show that no such holomorphic function can also satisfy the
trace identity in \eqref{eq:introtrace}. The Gaussian construction
retains that identity by allowing the zero set to change.

\section{From an isolated singularity to a smooth entire solution}
\label{sec:periodic}

Let \(E_n=\{Y\in\Sym(n):\tr Y=0\}\) and let
\(\Pi X=X-(\tr X)I/n\) be the orthogonal projection onto \(E_n\).
We use operators of the form
\begin{equation}\label{eq:graph}
 G(X)=\tr X+g(\Pi X),\qquad G(X+sI)=G(X)+ns.
\end{equation}
On the level \(G(X)=b\), the trace is \(b-g(\Pi X)\).
In particular, when \(b\) and \(g\) are bounded, a large matrix
on this level must have a large trace-free part. This observation
will be used at the maximum of the Hessian norm.

\begin{proposition}\label{prop:transfer}
Let \(n\ge2\) and let \(G\) in \eqref{eq:graph} be smooth and
uniformly elliptic, with \(g(0)=0\). Suppose
\begin{equation}\label{eq:decay}
 \norm g_\infty<\infty,\qquad
 \lim_{\substack{|Y|\to\infty\\Y\in E_n}} |Y|\,\norm{D^2g(Y)}=0 .
\end{equation}
Here the norm of the second differential is the bilinear operator
norm. Suppose \(v\) has locally Lipschitz gradient in \(B_1\),
is smooth in \(B_1\setminus\{0\}\), solves \(G(D^2v)=0\) there,
and has no quadratic expansion at zero.
Then \(G(D^2u)=0\) has a smooth solution on \(\R^n\) with
\[
 u(0)=0,\quad Du(0)=0,\quad \sup_{\R^n}|D^2u|<\infty,
 \quad |D^3u(0)|=\sup_{\R^n}|D^3u|=1.
\]
Every derivative of order at least two is bounded. If \(G\) is
real analytic, so is \(u\).
\end{proposition}

We record two facts used in the proof. Our convention for an
increasing operator \(G\) is that a \(C^2\) function \(\phi\)
touching a viscosity solution of \(G(D^2v)=b(x)\) from above at
\(x\) satisfies \(G(D^2\phi(x))\ge b(x)\). A test from below gives
the reverse inequality.

\begin{lemma}\label{lem:point}
If \(v\) is \(C^1\) near zero and solves \(G(D^2v)=b(x)\)
classically off zero, with \(G\) continuous and increasing and
\(b\) continuous, it solves the equation at zero in the viscosity sense.
\end{lemma}
\begin{proof}
We use the perturbation in~\cite[p.~13]{K}, allowing a continuous
right hand side. See also~\cite[Lemma 9.2]{CJMX}. For a test
\(\phi\) from above choose \(r>0\) with \(v-\phi\le0\) on
\(\overline B_r\) and equality at zero. Let \(x_s\) maximize
\(v-\phi-|x|^4-sx_1\) there, for \(s>0\). Comparison with the
value at zero gives
\[
 0\le v(x_s)-\phi(x_s)-|x_s|^4-s(x_s)_1\le-|x_s|^4+s|x_s|.
\]
The gradient at zero is \(-s e_1\), so \(0<|x_s|\le s^{1/3}\).
For \(s<r^3\) the maximum is interior, and
\[
 b(x_s)\le G(D^2\phi(x_s)+8x_s\otimes x_s+4|x_s|^2 I).
\]
For a test from below minimize \(v-\phi+|x|^4-sx_1\).
At its minimum \(y_s\) we have
\(0\ge |y_s|^4-s|y_s|\) and again \(y_s\ne0\). Hence
\[
 b(y_s)\ge G(D^2\phi(y_s)-8y_s\otimes y_s-4|y_s|^2 I).
\]
Letting \(s\downarrow0\) gives both inequalities.
\end{proof}

\begin{lemma}\label{lem:inverse}
On a smooth compact Riemannian manifold \(N\) without boundary
let \(L\) be a scalar linear uniformly elliptic operator of order two
with smooth coefficients, positive definite principal matrix
and \(L1\le-1\). For \(0<\alpha<1\) the map
\(L:C^{2,\alpha}(N)\to C^\alpha(N)\) is an isomorphism.
\end{lemma}
\begin{proof}
Use \(\Delta_N=\diver\nabla\) and set
\(L_s=(1-s)(\Delta_N-1)+sL\), \(0\le s\le1\).
At a positive maximum of \(h\) we have \(L_s h\le-h\).
Applying this also to \(-h\) yields \(\norm h_\infty\le\norm{L_s h}_\infty\).
The ellipticity and coefficient bounds are uniform in \(s\).
The interior Schauder estimate on finitely many nested coordinate
balls covering \(N\) gives
\[
 \norm h_{C^{2,\alpha}}\le C(\norm{L_s h}_{C^\alpha}+\norm h_\infty)
                          \le 2C\norm{L_s h}_{C^\alpha}.
\]
The starting operator \(\Delta_N-1\) is invertible. For smooth data this follows
from the coercive form
\(\int_N (|\nabla h|^2+h^2)\) for \(1-\Delta_N\) and elliptic
regularity. For \(C^\alpha\) data, local mollification with a
partition of unity gives smooth approximations converging uniformly
with bounded \(C^\alpha\) norms. The displayed estimate gives
a subsequence of solutions converging in \(C^2\). The limit retains
the \(C^{2,\alpha}\) bound by taking limits in the difference
quotients of its second derivatives. For completeness, if \(L_s\)
is invertible, then
\[
 L_t=L_s\big(I+(t-s)L_s^{-1}(L-\Delta_N+1)\big).
\]
The perturbation of \(I\) has operator norm at most
\(2C|t-s|\norm{L-\Delta_N+1}_{C^{2,\alpha}\to C^\alpha}\).
Thus one fixed step size works along the whole segment, by the
Neumann series~\cite[Chapters 5 and 6]{GT}.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:transfer}]
Use the torus \(\TT=\R^n/(4\mathbb Z)^n\), with \(B_1\) identified
with its image in the torus. Choose \(\chi\in C_c^\infty(B_1)\)
equal to one in \(B_{1/2}\). Extend \(w=\chi v\) by zero and put
\[
 f(x)=G(D^2w(x))-w(x)\quad(x\ne0),\qquad f(0)=-v(0).
\]
In \(B_{1/2}\) we have \(f=-v\). Elsewhere \(f\) is smooth.
Thus \(f\in C^{1,1}(\TT)\). Lemma~\ref{lem:point}, with
\(b=f+w\), gives \(G(D^2w)-w=f\) throughout \(\TT\).

Let \(f_m\) be the periodic convolutions of \(f\) with smooth
nonnegative mollifiers \(\eta_m\) of mass one and support in
\(B_{1/m}\). For \(k=0,1,2\), in the weak derivative sense,
\[
 D^k f_m=\eta_m*D^k f,\qquad
 |D^k f_m(x)|\le \int_{\TT}\eta_m(y)|D^k f(x-y)|\,\dd y
 \le\norm{D^k f}_\infty .
\]
In particular \(f_m\to f\) uniformly, and a single constant \(K\)
bounds the three norms. For \(0\le t\le1\) consider
\begin{equation}\label{eq:path}
                 G(D^2z)-z=t f_m\qquad\text{on }\TT .
\end{equation}
We do not yet know how far this path can be continued. We first
obtain bounds that hold at every parameter for which a smooth
solution exists.
At a maximum of \(z\) we have \(D^2z\le0\), hence
\(z=G(D^2z)-tf_m\le G(0)+K=K\).
At a minimum \(z\ge-K\). For a unit vector \(e\),
differentiation gives
\[
 DG(D^2z):D^2z_e-z_e=t\partial_e f_m .
\]
The same maximum and minimum argument gives \(|z_e|\le K\) for
every \(e\). Taking the supremum over unit vectors yields
\begin{equation}\label{eq:c1}
                   \norm z_\infty\le K,\qquad \norm{Dz}_\infty\le K.
\end{equation}

Write \(H=D^2z\), \(Y=\Pi H\), \(A=DG(H)\), and \(L=A:D^2\).
The equation controls the missing trace component,
\begin{align}
 |\tr H|&=|z+t f_m-g(Y)|\le B:=2K+\norm g_\infty,\nonumber\\
 |H|^2&=|Y|^2+(\tr H)^2/n\le |Y|^2+B^2/n .\label{eq:trbound}
\end{align}
The chain rule gives
\[
 D^2G(H)[P,Q]=D^2g(Y)[\Pi P,\Pi Q],\qquad
 \norm{D^2G(H)}\le \norm{D^2g(Y)} .
\]
Choose \(R>0\) so that \(|Y|\norm{D^2g(Y)}\le\lambda/4\)
for \(|Y|\ge R\), and set \(T=2\max\{R,B/\sqrt n\}\).
If \(|H|\ge T\), then \(|Y|^2\ge 3|H|^2/4\) by
\eqref{eq:trbound}, and therefore
\begin{equation}\label{eq:small}
        |H|\norm{D^2G(H)}\le 2|Y|\norm{D^2g(Y)}\le\lambda/2 .
\end{equation}
This estimate is needed only for the matrices occurring in
\eqref{eq:path}.

We now use the Bernstein computation of Caffarelli and
Yuan~\cite[Theorem 2]{CY}, also used in~\cite[Appendix A]{C}.
Here the term \(-z\) supplies a positive multiple of \(|H|^2\).
Differentiating \eqref{eq:path} twice gives
\[
 A:\partial_i H=z_i+t(f_m)_i,\qquad
 L H_{ij}= H_{ij}+t(f_m)_{ij}
                   -D^2G(H)[\partial_i H,\partial_j H].
\]
Since \(L(a^2)=2aLa+2(Da)^TA Da\), we have
\begin{align*}
 L|H|^2
 &=2\sum_{i,j}(DH_{ij})^T A DH_{ij}+2|H|^2+2tH:D^2 f_m\\
 &\quad-2\sum_{i,j}H_{ij}D^2G(H)[\partial_iH,\partial_jH],\\
 \sum_{i,j}|H_{ij}|\,|\partial_iH|\,|\partial_jH|
 &\le |H|\left(\sum_{i,j}|\partial_iH|^2|\partial_jH|^2\right)^{1/2}
  = |H|\,|DH|^2 .
\end{align*}
At a maximum of \(|H|^2\) the principal matrix \(A\) is positive
definite and \(D^2|H|^2\le0\). We obtain
\[
 0\ge L|H|^2
 \ge 2(\lambda-|H|\norm{D^2G(H)})|DH|^2+2|H|(|H|-K).
\]
If \(|H|>\max\{T,K\}\) at this point, \eqref{eq:small} makes the
right hand side strictly positive. Thus
\begin{equation}\label{eq:hbound}
                   \norm{D^2z}_\infty\le C_0:=\max\{T,K\}
\end{equation}
for every \(m,t\) and every smooth solution of \eqref{eq:path}.

We claim that the third derivatives cannot satisfy a similar
bound. Suppose to the contrary that
\[
 C_1:=\sup\{\norm{D^3z}_\infty :
   m\ge1,\ t\in[0,1],\ z\text{ solves \eqref{eq:path} smoothly}\}<\infty .
\]
Fix \(m\), choose \(0<\alpha<1\), and let
\(I_m\) be the set of \(t\in[0,1]\) admitting a smooth solution.
It contains zero since \(G(0)=0\). At each smooth solution the
derivative in \(z\) of the map
\[
 (t,z)\longmapsto G(D^2z)-z-t f_m,\qquad
 \R\times C^{2,\alpha}(\TT)\longrightarrow C^\alpha(\TT)
\]
is \(h\mapsto DG(D^2z):D^2h-h\). The map is \(C^1\) by the
Hölder product estimate and Taylor's formula on bounded matrix
sets. Lemma~\ref{lem:inverse} and the implicit function theorem
give nearby solutions in \(C^{2,\alpha}\).

We check that these nearby solutions are smooth. For
\(D_{\delta,e}z(x)=(z(x+\delta e)-z(x))/\delta\), subtraction
of the two equations gives
\begin{align*}
 A_\delta:D^2D_{\delta,e}z-D_{\delta,e}z &= tD_{\delta,e}f_m,\\
 A_\delta(x)&=\int_0^1 DG\big((1-s)H(x)+sH(x+\delta e)\big)\,\dd s .
\end{align*}
The matrices lie between \(\lambda I\) and \(\Lambda I\).
For this fixed solution set \(M=\norm H_\infty\). Translations
preserve the Hölder seminorm on the flat torus, so
\[
 [A_\delta]_{C^\alpha}
 \le \sup_{|X|\le M}\norm{D^2G(X)}
       \int_0^1\big((1-s)[H]_{C^\alpha}+s[H]_{C^\alpha}\big)\,\dd s
 =\sup_{|X|\le M}\norm{D^2G(X)}[H]_{C^\alpha}.
\]
This bound may depend on the solution. Only uniformity in \(\delta\)
is needed. The two bounds
\[
 \norm{D_{\delta,e}z}_\infty\le\norm{Dz}_\infty,\qquad
 \norm{D_{\delta,e}f_m}_{C^\alpha}\le\norm{Df_m}_{C^\alpha}
\]
follow by integration along segments. On a finite cover of the
torus the interior Schauder estimate~\cite[Theorem 6.2]{GT} gives
\[
 \norm{D_{\delta,e}z}_{C^{2,\alpha}}
 \le C_z\big(\norm{Dz}_\infty+t\norm{Df_m}_{C^\alpha}\big),
\]
with \(C_z\) independent of \(\delta\). A subsequence converges in
\(C^2\) to \(z_e\) as \(\delta\to0\). Passing to the limit in the
Hölder quotients of its second derivatives gives
\(z_e\in C^{2,\alpha}\). Now \(DG(D^2z)\) is \(C^{1,\alpha}\), and
higher order Schauder estimates applied successively to the
equation for \(z_e\) give smoothness. Thus \(I_m\) is relatively open.

If \(t_i\in I_m\) tends to \(t\), the bounds
\eqref{eq:c1}, \eqref{eq:hbound} and the assumed third derivative
bound give a subsequence converging in \(C^2(\TT)\). The Hessian
of the limit is Lipschitz with constant at most \(C_1\), by passing
to the limit in
\[
 |D^2z_i(x)-D^2z_i(y)|\le C_1\,d_{\TT}(x,y).
\]
The equation passes to the limit, and the preceding regularity
argument makes the limit smooth. Hence \(I_m\) is closed and equals
\([0,1]\).

Let \(z_m\) be the resulting solutions at \(t=1\). If \(a\) is
the maximum of \(w-z_m\) at \(x\), then \(z_m+a\) touches \(w\)
from above there. If \(b\) is the minimum at \(y\), then
\(z_m+b\) touches from below. Consequently
\begin{align*}
 f(x)&\le G(D^2z_m(x))-w(x)=f_m(x)-a,\\
 f(y)&\ge G(D^2z_m(y))-w(y)=f_m(y)-b.
\end{align*}
This yields \(\norm{w-z_m}_\infty\le\norm{f_m-f}_\infty\to0\).
The same compactness argument, now as \(m\to\infty\), would give
a \(C^2\) subsequential limit equal to \(w\). Since \(w=v\) near
zero, this contradicts the hypothesis on \(v\).

It follows that there are smooth solutions \(z_j\) of
\eqref{eq:path}, with parameters \(m_j,t_j\) and points \(x_j\)
such that
\[
        M_j=|D^3z_j(x_j)|=\norm{D^3z_j}_\infty\longrightarrow\infty .
\]
We need no information on the limits of \(t_j\) or \(m_j\).
Extend \(z_j\) periodically, choose lifts of the \(x_j\) to \(\R^n\),
and write \(X_j(y)=x_j+y/M_j\). Define
\[
 U_j(y)=M_j^2\big(z_j(X_j(y))-z_j(x_j)-Dz_j(x_j)\cdot y/M_j\big).
\]
Direct differentiation gives
\begin{align*}
 DU_j(y)&=M_j(Dz_j(X_j(y))-Dz_j(x_j)),\\
 D^2U_j(y)&=D^2z_j(X_j(y)),&
 D^3U_j(y)&=M_j^{-1}D^3z_j(X_j(y)).
\end{align*}
In particular
\begin{equation}\label{eq:zoom}
 U_j(0)=0,\quad DU_j(0)=0,\quad \norm{D^2U_j}_\infty\le C_0,
 \quad |D^3U_j(0)|=\norm{D^3U_j}_\infty=1 .
\end{equation}
The new equation is \(G(D^2U_j)=b_j\), with
\(b_j=(z_j+t_j f_{m_j})\circ X_j\). The chain rule gives
\[
 \norm{b_j}_\infty\le2K,\qquad
 \norm{Db_j}_\infty\le 2K/M_j,\qquad
 \norm{D^2b_j}_\infty\le (C_0+K)/M_j^2 .
\]
Take a subsequence with \(b_j(0)\to c\). On every \(B_R\),
\[
 \norm{b_j-c}_{L^\infty(B_R)}
 \le |b_j(0)-c|+2KR/M_j\longrightarrow0 .
\]

A limit in \(C^2\) would lose the information that
\(|D^3U_j(0)|=1\). To get convergence of third derivatives, fix
\(0<\alpha<1\) and differentiate the equation once,
\[
 A_j:D^2(\partial_i U_j)=\partial_i b_j,\qquad A_j=DG(D^2U_j).
\]
For \(M_j\ge1\) we have
\begin{align*}
 |A_j(y)-A_j(y')|
 &\le\sup_{|X|\le C_0}\norm{D^2G(X)}\,|y-y'|,\\
 [\partial_i b_j]_{C^\alpha(B_{2R})}
 &\le (4R)^{1-\alpha}(C_0+K)/M_j^2,\\
 \sup_{B_{2R}}|DU_j|&\le 2RC_0,\qquad
 \sup_{B_{2R}}|U_j|\le 2R^2 C_0 .
\end{align*}
The last line follows by integrating along radii from zero.
Interior Schauder estimates~\cite[Theorem 6.2]{GT} now give
\[
 \norm{\partial_i U_j}_{C^{2,\alpha}(B_R)}
 \le C_R\big(2RC_0+\norm{\partial_i b_j}_{C^\alpha(B_{2R})}\big)
 \le C'_R .
\]
The constants depend on \(R\) but are independent of \(j\).
A diagonal subsequence converges to \(U\) in \(C^3_{\rm loc}(\R^n)\).
The uniform Hölder estimates for \(D^3U_j\) on each fixed ball
pass to \(D^3U\) by pointwise convergence. Thus \(G(D^2U)=c\), \(\norm{D^2U}_\infty\le C_0\),
\(|D^3U|\le1\) everywhere and \(|D^3U(0)|=1\).
Put
\[
 u(y)=U(y)-\frac{c}{2n}|y|^2 .
\]
Then \eqref{eq:graph} gives \(G(D^2u)=G(D^2U)-c=0\), and
\[
 \norm{D^2u}_\infty\le C_0+|c|/\sqrt n,\qquad D^3u=D^3U .
\]

Finally, at any \(a\in\R^n\) put
\(u_a(y)=u(a+y)-u(a)-Du(a)\cdot y\).
With \(M=\norm{D^2u}_\infty\), on \(B_2\) we have
\[
 |u_a|\le2M,\quad |Du_a|\le2M,\quad |D^2u_a|\le M,\quad
 [D^2u_a]_{C^\alpha(B_2)}\le4^{1-\alpha}.
\]
The equations \(DG(D^2u_a):D^2(\partial_i u_a)=0\) give a
uniform \(C^{3,\alpha}\) bound on a smaller ball. If \(u_a\)
is bounded in \(C^{k,\alpha}(B_r)\), \(k\ge3\), the coefficients
are bounded in \(C^{k-2,\alpha}(B_r)\), since the derivatives of
\(G\) are bounded on \(\{|X|\le M\}\). Schauder estimates for
\(\partial_i u_a\) give \(C^{k+1,\alpha}\) bounds for \(u_a\)
on \(B_{r'}\) for every \(1<r'<r\). Iterating and evaluating
at zero gives bounds independent of \(a\) for each order.
If \(G\) is analytic, the linearization has principal form
\(\xi^TDG(D^2u)\xi\ge\lambda|\xi|^2\). Morrey's interior
analyticity theorem~\cite{Mor} gives \(u\in C^\omega(\R^n)\).
\end{proof}

\section{Putting the equation in trace form}\label{sec:graph}

We next show how to obtain \eqref{eq:graph} and \eqref{eq:decay}
without changing the original zero level near the Hessians of the
singular solution. The trace-free projection is useful both here
and in the perturbation argument.

\begin{lemma}\label{lem:graph}
Let \(F_s:\Sym(n)\to\R\) be smooth and satisfy \eqref{eq:ell}.
Given \(R\ge1\), there exists \(g_0\in C_c^\infty(E_n)\) such that
\(G_0(X)=\tr X+g_0(\Pi X)\) is uniformly elliptic and
\begin{equation}\label{eq:level}
 G_0(X)=0\quad\Longleftrightarrow\quad F_s(X)=0
                   \qquad\text{whenever }|\Pi X|\le R .
\end{equation}
\end{lemma}
\begin{proof}
For \(Y\in E_n\) the function \(\tau\mapsto F_s(Y+\tau I)\) has
derivative between \(n\lambda\) and \(n\Lambda\). In particular
\[
 F_s(Y+\tau I)\ge F_s(Y)+n\lambda\tau\quad(\tau\ge0),\qquad
 F_s(Y+\tau I)\le F_s(Y)+n\lambda\tau\quad(\tau\le0).
\]
It has a unique zero \(\gamma(Y)\), smooth in \(Y\) by the implicit
function theorem. With \(a(Y)=-n\gamma(Y)\) and
\(G_*(X)=\tr X+a(\Pi X)\), we have
\[
 F_s(X)=0\ \Longleftrightarrow\
 \tr X/n=\gamma(\Pi X)\ \Longleftrightarrow\ G_*(X)=0 .
\]
For \(A=DF_s(Y+\gamma(Y)I)\) and \(Z\in E_n\), differentiation
gives \(A:Z+\tr(A)D\gamma(Y)[Z]=0\). Taking \(Y=\Pi X\)
and \(Z=\Pi P\), we get
\begin{align*}
 DG_*(X):P&=\tr P+\frac{n}{\tr A}\,A:\Pi P\\
 &=\tr P+\frac{n}{\tr A}
       \left(A:P-\frac{\tr P}{n}\tr A\right)
 =\frac{n}{\tr A}\, A:P .
\end{align*}
It follows that
\[
 \ell I\le DG_*(X)\le L_0 I,\qquad
 \ell=\lambda/\Lambda,\qquad L_0=\Lambda/\lambda .
\]
For a unit vector \(Z\in E_n\),
\(|Da(Y)[Z]|=|DG_*(Y):Z|\le\sqrt n L_0\). Hence for \(|Y|\ge1\),
\[
 |a(Y)|\le |a(0)|+\sqrt n L_0|Y|\le C_*|Y|,
 \qquad C_*=|a(0)|+\sqrt n L_0 .
\]

Fix a smooth function \(0\le\theta\le1\) equal to one on
\((-\infty,0]\) and zero on \([1,\infty)\). For \(b>0\) set
\[
 \chi_b(Y)=\theta\!\left(\frac{\log(|Y|/R)}b\right)
 \quad(Y\ne0),\qquad \chi_b(0)=1,\qquad g_0=\chi_b a .
\]
This cutoff is constant on \(|Y|\le R\) and vanishes on
\(|Y|\ge R e^b\). Its gradient in the transition region is
\[
 D\chi_b(Y)=\theta'\!\left(\frac{\log(|Y|/R)}b\right)
             \frac{Y}{b|Y|^2}.
\]
Identifying \(E_n\) with its dual and using that \(\Pi\) is
self-adjoint, we obtain
\begin{align*}
 DG_0(X)&=\chi_b(Y)DG_*(X)+(1-\chi_b(Y))I+a(Y)D\chi_b(Y),\\
 |a(Y)D\chi_b(Y)|&\le C_*\norm{\theta'}_\infty/b .
\end{align*}
Choose \(b\) so large that the last quantity is at most \(\ell/2\).
The sum of the first two terms is a convex combination of
\(DG_*(X)\) and \(I\). Since \(\ell\le1\le L_0\), this sum has all
its eigenvalues in \([\ell,L_0]\). Thus
\begin{equation}\label{eq:baseell}
       \tfrac{\ell}{2}I\le DG_0(X)\le(L_0+\ell/2)I
       \qquad (X\in\Sym(n)).
\end{equation}
On the prescribed cylinder \(G_0=G_*\), proving \eqref{eq:level}.
\end{proof}

We will use the following normalization several times. Given
\(G\) as in \eqref{eq:graph} and a solution \(v\) off zero, let
\begin{equation}\label{eq:shift}
 d=g(0),\qquad F=G-d,\qquad \widetilde v(x)=v(x)+\frac{d}{2n}|x|^2 .
\end{equation}
Then \(F(0)=0\) and off zero
\[
 F(D^2\widetilde v)=G(D^2v+(d/n)I)-d=G(D^2v)=0.
\]
Adding a quadratic polynomial preserves the failure of a quadratic
expansion. Replacing \(g\) by \(g-d\) preserves \eqref{eq:decay}.

\begin{corollary}\label{cor:smooth}
In dimension three there exist a smooth uniformly elliptic
operator \(F\) and a smooth entire solution \(u\) satisfying
\eqref{eq:main} and \eqref{eq:normal}.
\end{corollary}
\begin{proof}
Take the pair \(F_s,v_s\) in~\cite[Theorem 1.2]{CJMX}. The gradient
of \(v_s\) is globally Lipschitz, so at each \(x\ne0\) and for each
unit vector \(e\),
\[
 |D^2v_s(x)e|
 =\lim_{h\to0}\frac{|Dv_s(x+he)-Dv_s(x)|}{|h|}
 \le {\rm Lip}(Dv_s).
\]
In particular \(\sup_{x\ne0}|D^2v_s(x)|\le\sqrt3\,{\rm Lip}(Dv_s)\).
The scaling calculation \eqref{eq:scalingtest} applies to \(v_s\)
and excludes a quadratic expansion.
Choose \(R>1+\sup_{x\ne0}|\Pi D^2v_s(x)|\) in Lemma~\ref{lem:graph}.
Then \(G_0(D^2v_s)=0\) off zero, and \(g_0\) has compact support.
Apply \eqref{eq:shift} and Proposition~\ref{prop:transfer}.
\end{proof}

Before the normalization~\eqref{eq:shift}, the two zero levels
coincide near the Hessian image. The cutoff changes the graph only
far from that image.
A nonzero real analytic function cannot have compact support.
We next approximate the graph by analytic functions and correct
the resulting error in the equation.

\section{Perturbing the equation and the profile together}\label{sec:perturb}

From now on \(n=3\). Write \(E=E_3\) and choose an orthonormal
basis identifying \(E\) with \(\R^5\). For \(j\ge0\) write
\(C_b^j(E)\) for functions whose continuous derivatives of orders
zero through \(j\) are bounded, with the sum of their supremum
norms. We use either one of the kernels
\begin{equation}\label{eq:kernels}
 K^{\rm r}(Y)=c_{\rm r}(1+|Y|^2)^{-4},
 \qquad K^{\rm a}(Y)=c_{\rm a}\exp(-|Y|^2),
\end{equation}
where \(c_{\rm r}=12/\pi^3\) and \(c_{\rm a}=\pi^{-5/2}\).
Indeed, in polar coordinates, setting \(r=\tan\theta\) gives
\[
 \int_{\R^5}(1+|Y|^2)^{-4}\,\dd Y
 =\frac{8\pi^2}{3}\int_0^{\pi/2}\sin^4\theta\cos^2\theta\,\dd\theta
 =\frac{8\pi^2}{3}\,\frac{\pi}{32}=\frac{\pi^3}{12}.
\]
The Gaussian integral is \((\sqrt\pi)^5\). Fix one of the two
normalized kernels \(K\) and put
\[
 K_\eps(Y)=\eps^{-5}K(Y/\eps),\qquad
 \mathcal A_K=\operatorname{span}_{\R}
 \{K_\eps(\,\cdot-Z):\eps>0,\ Z\in E\}.
\]
Thus only finite sums are allowed. The first kernel is rational
with a strictly positive denominator on \(E\). For the second,
the complex extension of \(|Y-Z|^2\) in the exponent is
\(\sum_{i=1}^5(Y_i-Z_i)^2\) in these coordinates.

We will use two different approximation estimates. First, the
fixed function \(g_0\) from Lemma~\ref{lem:graph} must be approximated
with three derivatives. Second, we must approximate a family of
corrections by a single linear map, for which one derivative in
the error estimate will suffice.

\begin{lemma}\label{lem:approx}
Fix a closed cube \(Q\subset E\). Given \(\delta>0\), there is
a linear map \(S\) of finite rank, given by a finite sum of
point evaluations on \(Q\) times elements of \(\mathcal A_K\),
such that for \(j=1,3\) and \(f\in C_c^{j+1}(E)\) supported in \(Q\),
\begin{equation}\label{eq:approx}
           \norm{Sf-f}_{C_b^j}\le\delta\norm{f}_{C_b^{j+1}} .
\end{equation}
For fixed \(S\), the map \(C(Q)\to C_b^3(E)\) is bounded.
Every \(p\in\mathcal A_K\) satisfies \eqref{eq:decay}.
\end{lemma}
\begin{proof}
Both kernels have finite first moment \(m_1=\int_E|Z|K(Z)\,\dd Z\).
Indeed the radial integral at infinity for the rational kernel
is bounded by \(C\int_1^\infty r^{5-8}\,\dd r\), and the Gaussian
has finite moments of all orders. For \(0\le i\le j\),
\begin{align*}
 D^i(K_\eps*f-f)(Y)
 &=\int_E K(Z)\big(D^if(Y-\eps Z)-D^if(Y)\big)\,\dd Z,\\
 \norm{D^i(K_\eps*f-f)}_\infty
 &\le \eps m_1\norm{D^{i+1}f}_\infty .
\end{align*}
Choose \(\eps\) so that \(\eps m_1\le\delta/2\).
Partition \(Q\) into cubes \(Q_l\) of diameter at most \(h\),
choose \(Z_l\in Q_l\), and set
\[
 Sf(Y)=\sum_l |Q_l| f(Z_l)K_\eps(Y-Z_l).
\]
For \(Z\in Q_l\), adding and subtracting the term
\(f(Z_l)D^iK_\eps(Y-Z)\) gives
\begin{align*}
 &|f(Z)D^iK_\eps(Y-Z)-f(Z_l)D^iK_\eps(Y-Z_l)|\\
 &\qquad\le h\left(\norm{Df}_\infty\norm{D^iK_\eps}_\infty+
                 \norm f_\infty\norm{D^{i+1}K_\eps}_\infty\right).
\end{align*}
All derivatives up to order four of the fixed kernel are bounded.
Integrating on each cube and summing gives
\[
 \norm{Sf-K_\eps*f}_{C_b^j}
 \le h |Q|\left(\sum_{i=0}^j
  \big(\norm{D^iK_\eps}_\infty+\norm{D^{i+1}K_\eps}_\infty\big)\right)
             \norm f_{C_b^1}.
\]
For the chosen \(\eps\), take \(h\) small enough to make the factor
of \(\norm f_{C_b^1}\) at most \(\delta/2\) for both orders.
This proves \eqref{eq:approx}. For any continuous \(f\) on \(Q\),
\(\norm{Sf}_{C_b^3}\le |Q|\norm f_{C(Q)}\norm{K_\eps}_{C_b^3}\).

Finally, writing \(b=1+|Y|^2\), we have
\begin{align*}
 D^2(b^{-4})&=-8b^{-5}I_5+80b^{-6}Y\otimes Y,\\
 D^2(e^{-|Y|^2})&=e^{-|Y|^2}(4Y\otimes Y-2I_5).
\end{align*}
The first expression is \(O(|Y|^{-10})\) at infinity.
The second decays faster than any power. Since
\(D^2 K_\eps(Y-Z)=\eps^{-7}D^2K((Y-Z)/\eps)\) and
\(|Y-Z|\ge |Y|/2\) for \(|Y|\ge2|Z|\), each summand is bounded
and has the required second derivative decay. Finite sums preserve
both properties.
\end{proof}

We give a form of the simultaneous perturbation argument of
Kim~\cite[Proposition 6.1]{K}. In that argument a change in the
operator compensates for a possible kernel in the linearization
with respect to the profile. We implement this correction directly
on \(E\), using Lemma~\ref{lem:approx} for both choices in
\eqref{eq:kernels}.

\begin{proposition}\label{prop:ift}
Let \(N\) be a smooth compact manifold without boundary and
\(\cH\) a linear differential operator of order two with smooth
coefficients from scalar functions on \(N\) to \(\Sym(3)\)-valued
functions. Let \(G_0(X)=\tr X+g_0(\Pi X)\) be uniformly elliptic
with \(g_0\in C_c^\infty(E)\). Assume that \(h_0\in C^\infty(N)\)
satisfies
\[
 G_0(\cH h_0)=0,\qquad
 \iota=\Pi\cH h_0:N\longrightarrow E
       \quad\text{is a smooth embedding}.
\]
Assume that \(Lk=DG_0(\cH h_0):\cH k\) is uniformly elliptic
with positive definite principal matrix on \(N\).
For \(0<\alpha<1\) and either choice of \(K\) there are
\(p_j\in\mathcal A_K\) and \(h_j\in C^{2,\alpha}(N)\) satisfying
\begin{align}
 p_j&\longrightarrow g_0\ \text{in }C_b^3(E),&
 h_j&\longrightarrow h_0\ \text{in }C^{2,\alpha}(N),\label{eq:close}\\
 G_j(\cH h_j)&=0,&
 G_j(X)&=\tr X+p_j(\Pi X).\label{eq:exact}
\end{align}
The operators \(G_j\) are uniformly elliptic with common constants
for all sufficiently large \(j\).
\end{proposition}

\begin{proof}
Set \(\X=C^{2,\alpha}(N)\), \(\Y=C^\alpha(N)\) and
\(\mathcal B=C_b^3(E)\). Define
\[
 \mathcal P(q,h)=\tr(\cH h)+q(\Pi\cH h)
       \quad\text{from }\mathcal B\times\X\text{ to }\Y .
\]
This map is \(C^1\). To see the precise regularity needed, put
\(H=\Pi\cH h\) and \(V=\Pi\cH k\). Then
\(\norm V_{C^\alpha}\le C\norm k_\X\). On bounded sets we have
\begin{align*}
 q(H+V)-q(H)-Dq(H)[V]
   &=\int_0^1(1-s)D^2q(H+sV)[V,V]\,\dd s,\\
 [D^2q(H+sV)]_{C^\alpha}
   &\le \norm{D^3q}_\infty([H]_{C^\alpha}+[V]_{C^\alpha}).
\end{align*}
Using \([ab]_{C^\alpha}\le\norm a_\infty[b]_{C^\alpha}
 +\norm b_\infty[a]_{C^\alpha}\) yields
\begin{align*}
 \norm{q(H+V)-q(H)-Dq(H)[V]}_\Y
     &\le C\norm q_{\mathcal B}\norm k_\X^2,\\
 \norm{p(H+V)-p(H)}_\Y
     &\le C\norm p_{\mathcal B}\norm k_\X .
\end{align*}
The second inequality follows by integrating \(Dp(H+sV)[V]\)
over \(0\le s\le1\). For continuity in \(h\) use
\[
 Dq(H+V)-Dq(H)=\int_0^1D^2q(H+sV)[V,\cdot]\,\dd s .
\]
The bound on \([D^2q(H+sV)]_{C^\alpha}\) above gives
\(\norm{Dq(H+V)-Dq(H)}_{C^\alpha}\le C\norm q_{\mathcal B}\norm k_\X\).
These bounds prove differentiability and continuity of the derivative.
At \((g_0,h_0)\) we have
\[
 \left.\frac{\mathrm d}{\mathrm d s}\right|_{s=0}
 \mathcal P(g_0-sp,h_0+sk)=Lk-p\circ\iota .
\]

Choose \(\mu>1+\max\{0,\sup_N L1\}\).
With \(J:\X\to\Y\) the inclusion, the operator \(B=L-\mu J\)
is an isomorphism by Lemma~\ref{lem:inverse}. We want to generate
the term \(-\mu k\) by changing \(q\). If the change were
\(-\mu\mathcal E k\) with \((\mathcal E k)\circ\iota=k\), the
derivative would be exactly \(B\). It suffices to approximate
this identity closely enough to retain invertibility.

Since \(\iota(N)\) is a compact smooth embedded submanifold of
\(E\), the tubular neighborhood theorem gives a smooth nearest
point projection \(\pi\) onto it on a neighborhood \(V_0\).
Take \(\eta\in C_c^\infty(V_0)\) equal to one near \(\iota(N)\).
Extend by zero the function
\[
 \mathcal E k(Y)=\eta(Y)k(\iota^{-1}(\pi(Y)))\qquad(Y\in V_0).
\]
It satisfies
\[
 (\mathcal E k)\circ\iota=k,\qquad
 \norm{\mathcal E k}_{C_b^2}\le C_E\norm k_\X .
\]
Indeed, writing \(r=\iota^{-1}\circ\pi\) in local coordinates,
\[
 D(k\circ r)=Dk(r)Dr,\qquad
 D^2(k\circ r)=D^2k(r)[Dr,Dr]+Dk(r)D^2r .
\]
All derivatives of the fixed maps through order two are bounded
on the finitely many compact coordinate patches needed on \(\supp\eta\).

Choose one cube \(Q\) containing \(\supp\eta\) and \(\supp g_0\)
in its interior. For \(S\) in Lemma~\ref{lem:approx} set
\(T=\mu S\mathcal E\). This is a bounded linear map
\(\X\to\mathcal B\) with range in \(\mathcal A_K\). Restriction to
\(\iota(N)\) satisfies
\(\norm{p\circ\iota}_\Y\le C_\iota\norm p_{C_b^1}\)
by the mean value theorem and compactness. Thus
\begin{align*}
 \norm{(Tk)\circ\iota-\mu k}_\Y
 &\le \mu C_\iota\norm{S\mathcal E k-\mathcal E k}_{C_b^1}
 \le \mu C_\iota C_E\delta\norm k_\X .
\end{align*}
Fix \(\delta\) so small that
\(\norm{B^{-1}}\mu C_\iota C_E\delta<1\), and keep this \(T\)
fixed. The map \(Ak=Lk-(Tk)\circ\iota\) is invertible, since
\[
 A=B\big(I+B^{-1}(A-B)\big),\qquad
 \norm{B^{-1}(A-B)}_{\X\to\X}<1 .
\]
The inverse of the second factor is the convergent Neumann series.

Consider \(\Psi(q,k)=\mathcal P(q-Tk,h_0+k)\).
We have \(\Psi(g_0,0)=0\) and \(D_k\Psi(g_0,0)=A\).
Apply Lemma~\ref{lem:approx} again, this time with tolerances
\(1/j\), to obtain \(q_j=S_jg_0\in\mathcal A_K\) with
\[
           \norm{q_j-g_0}_{\mathcal B}
                    \le j^{-1}\norm{g_0}_{C_b^4}.
\]
The implicit function theorem supplies \(k_j\to0\) in \(\X\)
with \(\Psi(q_j,k_j)=0\) for large \(j\). Set
\[
                      h_j=h_0+k_j,\qquad p_j=q_j-Tk_j .
\]
Both terms in \(p_j\) lie in the same linear space \(\mathcal A_K\),
and
\[
 \norm{p_j-g_0}_{\mathcal B}
 \le \norm{q_j-g_0}_{\mathcal B}+\norm T_{\X\to\mathcal B}\norm{k_j}_\X
 \longrightarrow0 .
\]
This proves \eqref{eq:close} and \eqref{eq:exact}. Finally,
for every \(X\) and \(P\),
\[
 |(DG_j(X)-DG_0(X)):P|
 =|D(p_j-g_0)(\Pi X)[\Pi P]|
 \le \norm{D(p_j-g_0)}_\infty |P|.
\]
For \(P=\xi\otimes\xi\) the last factor is \(|\xi|^2\).
The global lower ellipticity bound of \(G_0\) therefore decreases
by at most a quantity tending to zero, and the upper bound increases
by at most the same quantity.
\end{proof}

\section{The three-dimensional profile}\label{sec:profile}

\begin{proof}[Proof of Theorem~\ref{th:main}]
We need a specific property of the solution in~\cite{CJMX}.
Take \(v_s\) given by formula (2.9) there, with \(\rho\) sufficiently
small as in the proof of Theorem~1.2 on pp.~89--90.
In addition to the properties used in Corollary~\ref{cor:smooth},
Lemma~2.2 of~\cite{CJMX} gives, for
\(H_s(x)=D^2v_s(x)\) on \(\R^3\setminus\{0\}\),
\begin{equation}\label{eq:cjmx}
 \operatorname{rank}DH_s(x)=3,\qquad
 H_s(x)=H_s(y)\quad\Longleftrightarrow\quad
 x=\rho^k y\quad\text{for some }k\in\mathbb Z .
\end{equation}

Let \(T_0=-\log\rho\). The coordinates \(t=\log|x|\) and
\(\omega=x/|x|\) identify the quotient by the dilations
\(\rho^\mathbb Z\) with the compact manifold
\(\sM=(\R/T_0\mathbb Z)\times\Sph\).
Define
\[
 h_0(t,\omega)=e^{-2t}v_s(e^t\omega).
\]
Since \(e^{-T_0}=\rho\), the identity
\(v_s(\rho x)=\rho^2v_s(x)\) gives \(h_0(t-T_0,\omega)=h_0(t,\omega)\).
For a general profile \(h\) on \(\sM\), set
\begin{equation}\label{eq:profile}
 v_h(r\omega)=r^2h(\log r,\omega),\qquad
 \cH h(t,\omega)=D^2v_h(e^t\omega).
\end{equation}
Twice differentiating \(v_h(\rho x)=\rho^2v_h(x)\) gives
\(\rho^2D^2v_h(\rho x)=\rho^2D^2v_h(x)\), so the second map in
\eqref{eq:profile} is well defined on \(\sM\).

We compute \(\cH\) in order to check ellipticity on the quotient.
Use \(\nabla_S\) and \(\nabla_S^2\) for the spherical gradient
and covariant Hessian. First,
\[
 \partial_r v_h=r(2h+h_t),\quad
 \partial_{rr}v_h=2h+3h_t+h_{tt},\quad
 Dv_h=r\big((2h+h_t)\omega+\nabla_S h\big).
\]
Extend tangent vectors \(e,f\in\omega^\perp\) constantly along
the ray. Since \(D_e r=D_e t=0\) and \(D_e\omega=e/r\), we get
\begin{align*}
 D^2v_h(\omega,e)
 &=\partial_r(r\nabla_S h)\cdot e=\nabla_S(h+h_t)\cdot e,\\
 D^2v_h(e,f)
 &= r(2h+h_t)D_e\omega\cdot f+rD_e(\nabla_S h)\cdot f\\
 &=(2h+h_t)e\cdot f+\nabla_S^2h(e,f).
\end{align*}
Thus in an orthonormal frame with first vector \(\omega\),
\begin{equation}\label{eq:block}
 \cH h=
 \begin{pmatrix}
 h_{tt}+3h_t+2h & \big(\nabla_S(h+h_t)\big)^T\\
 \nabla_S(h+h_t)&\nabla_S^2 h+(2h+h_t)I_2
 \end{pmatrix}.
\end{equation}
The corresponding bilinear form is always regarded as a matrix
in the fixed Cartesian coordinates when applying an operator.
No rotational invariance of \(F_s\) is assumed.

Choose \(G_0\) as in Corollary~\ref{cor:smooth}, before the
normalization \eqref{eq:shift}. Then \(H_0=\cH h_0\) takes values
in \(G_0^{-1}(0)\). The map \((t,\omega)\mapsto e^t\omega\)
is locally a diffeomorphism on the covering space. It follows
from \eqref{eq:cjmx} that \(H_0\) is an injective immersion of
\(\sM\). Projection onto \(E\) loses no information on this level.
In fact the identity \(G_0(H_0)=0\) gives
\[
 \iota=\Pi H_0,\qquad H_0=\iota-\tfrac13 g_0(\iota)I .
\]
If \(\iota(p)=\iota(p')\), this formula gives \(H_0(p)=H_0(p')\)
and \(p=p'\). If \(D\iota(p)[a]=0\), it gives
\[
 DH_0(p)[a]=D\iota(p)[a]
 -\tfrac13Dg_0(\iota(p))[D\iota(p)[a]]I=0,
\]
hence \(a=0\). Thus \(\iota\) is an injective immersion and,
by compactness, an embedding.

For a cotangent vector \((s,\zeta)\) at \((t,\omega)\), identify
\(\zeta\) with a vector in \(\omega^\perp\) by the spherical metric.
Replacing the second derivatives in \eqref{eq:block} by the
products of their covector components gives
\[
 \begin{pmatrix}s^2&s\zeta^T\\s\zeta&\zeta\otimes\zeta\end{pmatrix}
           =(s\omega+\zeta)\otimes(s\omega+\zeta).
\]
For the principal quadratic form of \(Lk=DG_0(H_0):\cH k\),
\eqref{eq:baseell} gives
\[
 \tfrac{\ell}{2}(s^2+|\zeta|^2)
 \le (s\omega+\zeta)^TDG_0(H_0)(s\omega+\zeta)
 \le (L_0+\ell/2)(s^2+|\zeta|^2),
 \qquad L_0=\Lambda/\lambda .
\]
There is a genuine obstruction to inverting \(L\) itself.
The translates \(h_0(t+b,\omega)\) solve the same profile equation
by \eqref{eq:block}. Differentiating in \(b\) at zero gives
\(L(\partial_t h_0)=0\). If \(\partial_t h_0\) vanished identically,
\eqref{eq:block} would make \(H_0\) independent of \(t\), contrary
to its rank in \eqref{eq:cjmx}.

We can now apply Proposition~\ref{prop:ift} with \(N=\sM\).
For either choice in \eqref{eq:kernels}, let \(h_j,p_j,G_j\)
be as in \eqref{eq:close}--\eqref{eq:exact}. Discard finitely
many indices so that all \(G_j\) have common ellipticity constants.
Write \(v_j=v_{h_j}\).
On every annulus \(v_j\) is \(C^{2,\alpha}\) and solves
\(G_j(D^2v_j)=0\). The difference quotient argument in the proof
of Proposition~\ref{prop:transfer} applies on a slightly larger
annulus with right hand side zero and no zeroth order term. In
particular, for two nested annuli \(A'\Subset A\) and \(0<|\delta|<\delta_0\) with
\(\delta_0\) sufficiently small,
\[
 \norm{D_{\delta,e}v_j}_{C^{2,\alpha}(A')}
 \le C_{j,A',A}\norm{D_{\delta,e}v_j}_{L^\infty(A)}
 \le C_{j,A',A}\sup_{A^+}|Dv_j|
\]
with \(A^+\) an annulus compactly containing \(\overline A\) off zero.
Here the coefficients are the averages of \(DG_j\) along the
segments between the two Hessians, as in Section~\ref{sec:periodic}.
Letting \(\delta\to0\) and iterating gives smoothness off zero.
Both kernels are real analytic. The uniform ellipticity of \(G_j\)
and~\cite{Mor} give real analyticity there.

The bounds in \eqref{eq:close}, the gradient formula and
\eqref{eq:block} give a constant \(C\) such that
\[
 |v_j(x)|\le C|x|^2,\qquad |Dv_j(x)|\le C|x|,\qquad
 |D^2v_j(x)|\le C\quad(x\ne0).
\]
Take \(v_j(0)=0\). The first bound gives \(Dv_j(0)=0\), and the
second gives continuity of the gradient there. On a segment
missing zero the third bound gives
\(|Dv_j(x)-Dv_j(y)|\le C|x-y|\) by integration. On a segment
through zero the same estimate follows by adding the two bounds
on the parts of lengths \(|x|\) and \(|y|\).

We check that no new dilation factors appear under perturbation.
Write \(H_j=\cH h_j\) and fix \(\omega_0\in\Sph\). The fiber
description in \eqref{eq:cjmx} and compactness give
\[
 a=\min_{T_0/3\le s\le 2T_0/3}
     |H_0(s,\omega_0)-H_0(0,\omega_0)|>0 .
\]
By \eqref{eq:close} and \eqref{eq:block}, for all large \(j\),
\begin{equation}\label{eq:periodgap}
 \min_{T_0/3\le s\le 2T_0/3}|H_j(s,\omega_0)-H_j(0,\omega_0)|
 \ge a-2\norm{H_j-H_0}_\infty>a/2 .
\end{equation}
Suppose \(v_j(rx)=r^2v_j(x)\) for all \(x\), with \(r>0\).
Differentiating twice shows that \(\log r\) is a period of \(H_j\)
in \(t\). If \(\log r\notin T_0\mathbb Z\), then
\(\tau=\operatorname{dist}(\log r,T_0\mathbb Z)\) is also a period,
with \(0<\tau\le T_0/2\). For \(\tau\ge T_0/3\) this contradicts
\eqref{eq:periodgap} directly. Otherwise take
\(m=\lceil T_0/(3\tau)\rceil\). Then
\[
 T_0/3\le m\tau<T_0/3+\tau<2T_0/3 ,
\]
again contradicting \eqref{eq:periodgap}. Conversely \(v_j\)
has every scale \(\rho^k\) by \eqref{eq:profile}. This proves
\eqref{eq:scales} for \(v_j\). Its Hessian is nonconstant by
\eqref{eq:periodgap}, so \eqref{eq:scalingtest} also rules out a
quadratic expansion at zero.

Fix one such \(j\) for which \(G_j\) is also uniformly elliptic.
Normalize by \eqref{eq:shift}, namely
\[
 d=p_j(0),\qquad
 F(X)=\tr X+p_j(\Pi X)-d,\qquad v(x)=v_j(x)+\tfrac{d}{6}|x|^2 .
\]
Since \(v(rx)-r^2v(x)=v_j(rx)-r^2v_j(x)\), this normalization
preserves \eqref{eq:scales}. Lemma~\ref{lem:point} gives the
viscosity equation at zero. The function
\(p_j-d\) satisfies \eqref{eq:decay} by Lemma~\ref{lem:approx}.
Proposition~\ref{prop:transfer} gives the required analytic entire
solution \(u\) for exactly this \(F\).

\Needspace{10\baselineskip}
Absorbing the normalization factors into real coefficients
\(a_l\), we can write \(p_j(Y)\) as
\[
 \sum_{l=1}^m\frac{a_l}{(\eps_l^2+|Y-Z_l|^2)^4}
 \quad\text{or}\quad
 \sum_{l=1}^m a_l\exp\!\left(-\frac{|Y-Z_l|^2}{\eps_l^2}\right),
 \qquad \eps_l>0 .
\]
In the first case a common denominator is the product of the
strictly positive denominators. In the second case we extend
\(\Pi\) complex linearly. For \(Z\in\Sym(3,\C)\) and \(Y=\Pi Z\)
the extension is
\[
 F(Z)=\tr Z+\sum_{l=1}^m a_l
 \exp\!\left(-\eps_l^{-2}\sum_{i=1}^5(Y_i-(Z_l)_i)^2\right)-d .
\]
Each exponent is a polynomial in the entries of \(Z\).
The two constructions may give different solutions.
\end{proof}

\Needspace{12\baselineskip}
\section{The dimension threshold and behavior at infinity}\label{sec:scale}

Theorem~\ref{th:main} determines the first dimension of failure
for smooth entire solutions with bounded Hessian. We give the
short planar argument to make the distinction explicit.

\begin{corollary}\label{cor:threshold}
A smooth uniformly elliptic equation \eqref{eq:pde} admitting a
nonquadratic smooth entire solution with bounded Hessian exists
exactly in dimensions \(n\ge3\).
\end{corollary}
\begin{proof}
In dimension one strict monotonicity fixes \(u''\). In dimension
two let \(u\) be such a smooth solution, and put \(w=\partial_i u\).
Then \(Dw\) is bounded and
\[
        A:D^2w=0,\qquad A=DF(D^2u),\qquad \lambda I\le A\le\Lambda I .
\]
In an eigenbasis of \(D^2w\) the two eigenvalues are \(a,-b\)
with \(a,b\ge0\), since a nonzero semidefinite matrix cannot be
orthogonal to \(A\). Either both vanish or
\(A_{11}a=A_{22}b\), giving
\(\lambda/\Lambda\le a/b\le\Lambda/\lambda\).
In both cases
\[
 |D^2w|^2=a^2+b^2\le (2\Lambda/\lambda)ab
                         =-(2\Lambda/\lambda)\det D^2w .
\]
Set \(C=2\Lambda/\lambda\). In fixed Cartesian coordinates
\[
 \det D^2w=\partial_1(w_1w_{22})-\partial_2(w_1w_{12}),
\]
since the two third order terms cancel. With a compactly supported
Lipschitz function \(\eta\), integration by parts gives
\begin{align*}
 I_\eta:=\int_{\R^2}\eta^2|D^2w|^2
 &\le 2C\int_{\R^2}\eta w_1(\eta_1 w_{22}-\eta_2w_{12})\\
 &\le 2C\norm{Dw}_\infty I_\eta^{1/2}
                      \left(\int_{\R^2}|D\eta|^2\right)^{1/2}.
\end{align*}
Fix \(r>0\). For \(R>r\) take \(\eta=1\) on \(B_r\), zero
outside \(B_R\), and \(\eta(x)=\log(R/|x|)/\log(R/r)\) in between.
Then
\[
 \int_{\R^2}|D\eta|^2=\frac{2\pi}{\log^2(R/r)}\int_r^R\frac{\dd s}{s}
       =\frac{2\pi}{\log(R/r)},\qquad
 \int_{B_r}|D^2w|^2\le\frac{8\pi C^2\norm{Dw}_\infty^2}{\log(R/r)} .
\]
Let \(R\to\infty\). We get \(D^2w=0\) for each \(w=\partial_i u\).
Thus the Hessian is constant.

For \(n>3\), write \(X_{[3]}\) for the leading principal block of
order three. With \(F,u\) from Theorem~\ref{th:main} put
\[
 F_n(X)=F(X_{[3]})+\sum_{i=4}^n X_{ii},
 \qquad u_n(x)=u(x_1,x_2,x_3).
\]
Since \(P\ge0\) implies \(P_{[3]}\ge0\) and \(P_{ii}\ge0\),
\[
 \min\{\lambda,1\}\tr P\le F_n(X+P)-F_n(X)
                  \le\max\{\Lambda,1\}\tr P .
\]
The Hessian of \(u_n\) is block diagonal with blocks \(D^2u\)
and zero. Hence the equation and both derivative bounds persist.
\end{proof}

\begin{remark}\label{rem:linear}
Differentiating our equation also gives a linear example in
dimension three. Put \(A(x)=DF(D^2u(x))\) for \(F,u\) as in
Theorem~\ref{th:main} and \eqref{eq:introtrace}. Since
\(\sum_{i=1}^3|D^2u_i(0)|^2=1\), for some \(i\) the function
\(w=u_i\) satisfies
\[
 A(x):D^2w=0,\qquad \sup_{\R^3}|Dw|<\infty,\qquad
 |D^2w(0)|\ge 1/\sqrt3 .
\]
Both \(w\) and the uniformly elliptic coefficient matrix \(A\) are
real analytic. Moreover, \(\tr A=3\) by \eqref{eq:introtrace}.
For the related question in~\cite[Remark 2.1]{M}, examples with
\(Dw\to0\) at infinity and smooth coefficients are given
in~\cite[Theorem 1.1]{Clinear}.
\end{remark}

\Needspace{15\baselineskip}
What happens to \(u\) on large balls? Subtract its tangent plane
at zero and write \(u_R(x)=R^{-2}u(Rx)\), \(M=\sup|D^2u|\). Then
\[
 u_R(x)=\int_0^1(1-s)x^TD^2u(sRx)x\,\dd s,\qquad
 |u_R(x)|\le \tfrac12 M|x|^2,\qquad D^2u_R(x)=D^2u(Rx).
\]
For convex or concave \(F\), the Evans--Krylov estimate~\cite{Ev,Kr}
gives \([D^2u_R]_{C^\alpha(B_{1/2})}\le C\) independently of \(R\).
For fixed \(x,y\) and \(R>2\max\{|x|,|y|\}\) this would give
\[
 |D^2u(x)-D^2u(y)|
 =|D^2u_R(x/R)-D^2u_R(y/R)|
 \le C R^{-\alpha}|x-y|^\alpha\longrightarrow0 .
\]
For the solution in Theorem~\ref{th:main} we can choose \(x,y\)
with different Hessians. The points \(x/R,y/R\) then approach one
another while the Hessian values stay fixed. In fact every limit
of the rescalings as \(R\to\infty\) has a singularity at zero.

\begin{proposition}\label{prop:infinity}
Let \(F\) be smooth and uniformly elliptic and let \(u\) be any
nonquadratic smooth entire solution of \eqref{eq:pde} with bounded
Hessian. Write \(\mathcal P_2\) for the polynomials of degree at
most two. Then
\begin{equation}\label{eq:gap}
 \liminf_{R\to\infty}\ \frac{1}{R^2}
       \inf_{P\in\mathcal P_2}\norm{u-P}_{L^\infty(B_R)}>0 .
\end{equation}
Every locally uniform limit of \(u(R_j\,\cdot)/R_j^2\) for
\(R_j\to\infty\) is a viscosity solution with globally Lipschitz
gradient and no quadratic expansion at zero.
\end{proposition}
\begin{proof}
We may subtract the tangent plane at zero, since this leaves
the infimum unchanged and its rescalings converge to zero locally.
Set \(u_R(x)=u(Rx)/R^2\) and \(M=\norm{D^2u}_\infty\). Then
\[
 |u_R(x)|\le M|x|^2/2,\qquad |Du_R(x)|\le M|x|,\qquad
 |Du_R(x)-Du_R(y)|\le M|x-y| .
\]
In particular every sequence has a subsequence converging in
\(C^1_{\rm loc}\), with the last inequality passing to its limit.
Since \(F(D^2u_R)=0\), local uniform convergence gives the
viscosity equation for the limit. Indeed, for an upper test at
\(x_0\), add \(|x-x_0|^4\) to make the contact strict on a small
closed ball. Maximizers of the difference from the modified test
are interior for large \(j\) and tend to \(x_0\). The classical
inequality at the maximizers passes to the limit because the
quartic has zero Hessian at \(x_0\). Subtracting the quartic and
taking minima gives the lower test inequality.

Suppose \eqref{eq:gap} fails. Since
\(P\mapsto R^{-2}P(R\,\cdot)\) is a bijection of \(\mathcal P_2\),
there are \(R_j\to\infty\) and \(P_j\in\mathcal P_2\) with
\(\norm{u_{R_j}-P_j}_{L^\infty(B_1)}\to0\).
The \(P_j\) are bounded in \(L^\infty(B_1)\), hence precompact
in this finite dimensional space. After extraction \(P_j\to P\)
and \(u_{R_j}\to P\) uniformly on \(B_1\). The preceding stability
argument applied on \(B_1\) gives \(F(B)=0\), \(B=D^2P\).
For \(w_j=u_{R_j}-P\) we obtain one fixed equation
\[
 \widehat F(D^2w_j)=0,\qquad \widehat F(X)=F(B+X),\qquad
 \widehat F(0)=0,\qquad \norm{w_j}_{L^\infty(B_1)}\to0 .
\]
Translation preserves the ellipticity constants, and
\[
 \sup_{|X|\le1}\norm{D^2\widehat F(X)}
 \le \sup_{|Y|\le1+|B|}\norm{D^2F(Y)}<\infty .
\]
Since \(B\) is fixed, the smallness threshold in Savin's
theorem~\cite[Theorem 1.3]{S} is independent of \(j\). For all
large \(j\) we obtain \([D^2w_j]_{C^\alpha(B_{1/2})}\le C\)
for some \(\alpha>0\).
For fixed \(x,y\) and large \(j\) we conclude
\[
 |D^2u(x)-D^2u(y)|
 = |D^2w_j(x/R_j)-D^2w_j(y/R_j)|
 \le C R_j^{-\alpha}|x-y|^\alpha\to0.
\]
This would make \(u\) quadratic. Hence \eqref{eq:gap} holds.

Choose \(a>0\) smaller than the liminf. For fixed \(r>0\) and
large \(j\), changing variables gives
\[
 \inf_{P\in\mathcal P_2}\norm{u_{R_j}-P}_{L^\infty(B_r)}
 = R_j^{-2}\inf_{P\in\mathcal P_2}\norm{u-P}_{L^\infty(B_{rR_j})}
 \ge a r^2 .
\]
Distance to a fixed subset of a normed space is \(1\)-Lipschitz
by the triangle inequality. The same lower bound therefore holds
for every locally uniform limit and every \(r>0\). A quadratic
expansion would make this distance \(o(r^2)\), a contradiction.
\end{proof}

For the pair in Theorem~\ref{th:main} the argument leaves a
natural question. Can one choose \(R_j\to\infty\) so that
\(R_j^{-2}u(R_j\,\cdot)\to v\) locally uniformly?

\appendix
\section{Comparison with the Dirichlet construction}\label{sec:comparison}

Here we give a second proof of Theorem~\ref{th:main} using the
transfer theorem of~\cite{C}. We include the details to separate
the role of the dimension from the choice of the operator. This
argument does not prescribe either of the kernels in
\eqref{eq:kernels}.

\subsection{The two hypotheses of the transfer theorem}\label{app:transfer}
Let \(F\) be smooth and uniformly elliptic on \(\Sym(3)\), with
\(F(0)=0\). Theorem~3.1 of~\cite{C} requires smooth Dirichlet data
on \(\partial B_1\) for which there is no classical solution, and an
interior Hessian bound for bounded smooth solutions on \(B_1\).

For the first hypothesis, suppose \(v\) solves the equation in
\(B_1\) in the viscosity sense, is smooth off zero and has no
quadratic expansion at zero. Prescribe the boundary values of
\(v_r(x)=r^{-2}v(rx)\) for some \(0<r<1\). If a classical solution \(z\) took these values,
comparison~\cite[(2.2)]{C} would give
\[
 \norm{z-v_r}_{L^\infty(B_1)}
 \le\max_{\partial B_1}|z-v_r|=0 .
\]
Taylor's formula for \(z\) at zero would then give the missing
quadratic expansion.

For the second hypothesis, let \(F(X)=\tr X+g(\Pi X)\), with \(g\)
bounded and \(|Y|\norm{D^2g(Y)}\to0\) as \(|Y|\to\infty\).
On \(F(X)=0\) we have
\[
 |X|^2=|\Pi X|^2+\tfrac13 g(\Pi X)^2,\qquad
 |X|\norm{D^2F(X)}
 \le \sqrt{|\Pi X|^2+\tfrac13\norm g_\infty^2}\,\norm{D^2g(\Pi X)}.
\]
The right hand side tends to zero as \(|X|\to\infty\) on this level.
For \(a\in B_b\), \(0<b<1\), apply the third alternative of
Caffarelli and Yuan~\cite[Theorem 2]{CY} to
\(z_a(x)=(1-b)^{-2}z(a+(1-b)x)\), where \(F(D^2z)=0\) on \(B_1\).
Since \(D^2z_a(0)=D^2z(a)\) and
\(\norm{z_a}_{L^\infty(B_1)}\le(1-b)^{-2}\norm z_{L^\infty(B_1)}\),
the estimate gives, for a fixed threshold \(\chi\) in that theorem,
\[
 \sup_{B_b}|D^2z|
 \le C\big((1-b)^{-2}\norm z_{L^\infty(B_1)}+\chi\big),\qquad 0<b<1 .
\]

For \(v_s\) we still have to arrange this decay. Lemma~\ref{lem:graph}
gives \(g_0\) of compact support with
\(\Delta v_s+g_0(\Pi D^2v_s)=0\) off zero and with the resulting
operator uniformly elliptic. Put \(d=g_0(0)\) and set
\[
 F(X)=\tr X+g_0(\Pi X)-d,\qquad v(x)=v_s(x)+\tfrac d6|x|^2 .
\]
Then \(\Pi D^2v=\Pi D^2v_s\), so for \(x\ne0\)
\[
 F(D^2v)=\Delta v_s+d+g_0(\Pi D^2v_s)-d=0 .
\]
Adding this quadratic leaves the singularity intact.
Lemma~\ref{lem:point} gives the viscosity equation at zero.
Thus \cite[Theorem 3.1]{C} gives Corollary~\ref{cor:smooth}
without the periodic argument. The cutoff alone cannot give an
analytic example, since a compactly supported real analytic
function on \(E\) vanishes identically.

\subsection{A block construction for the rational equation}\label{app:block}
Kim's Propositions~2.1 and~6.1~\cite{K} concern operators on
\(\Sym(4)\). We apply them to the three-dimensional profile in
\eqref{eq:profile}. Recall that \(H_0=\cH h_0\) embeds \(\sM\)
into \(\Sym(3)\) by \eqref{eq:cjmx}. Give \(\sM\) the distance
\(d(p,q)=|H_0(p)-H_0(q)|\).
Near any point, three components of \(H_0\) give local coordinates.
The remaining components depend smoothly on them, so \(d\) is
locally comparable to coordinate distance, as required in~\cite{K}.

We first check the eigenvalue bound in~\cite[(2.2)]{K} before
passing to four dimensions. Put \(D=H_0(p)-H_0(q)=D_+-D_-\),
where \(D_\pm\) are its positive and negative parts. By ellipticity,
\[
 0=F_s(H_0(p))-F_s(H_0(q))
 \le\Lambda\tr D_+-\lambda\tr D_- .
\]
Hence \(\lambda_{\max}(D)\ge0\), and
\[
 d(p,q)\le\tr D_++\tr D_-
 \le 3(1+\Lambda/\lambda)\lambda_{\max}(D).
\]
Write \(c=[3(1+\Lambda/\lambda)]^{-1}\).

We want the trace-free projection in Kim's construction to agree
with \(\Pi\) on the upper block. Write \(JX=\operatorname{diag}(X,0)\)
and take \(W=\R\operatorname{diag}(1,1,1,-3)\). In the notation
of~\cite[Section 2]{K}, with \(\pi_4\) the projection onto
\((\R I_4+W)^\perp\), we have
\[
 \pi_4 JX=J(\Pi X),\qquad
 \mathcal L_W(JX)=
 \max_{\substack{A\ge0,\ \tr A=1\\ A\perp W}} A:JX
 =\tfrac34\lambda_{\max}(X).
\]
Indeed \(4J(I_3)=3I_4+\operatorname{diag}(1,1,1,-3)\), so
\(JX-J(\Pi X)\in\R I_4+W\), and \(J(\Pi X)\) is orthogonal to that
space. For the second identity, put \(s=\sum_{i=1}^3 A_{ii}\).
Then \(s+A_{44}=1\) and \(s-3A_{44}=0\), giving
\(A:JX\le s\lambda_{\max}(X)=\tfrac34\lambda_{\max}(X)\),
with equality for \(A=\operatorname{diag}(\tfrac34 e\otimes e,\tfrac14)\)
when \(e\) is a unit eigenvector for \(\lambda_{\max}(X)\).

A translation ensures that the matrices have eigenvalues of both
signs while leaving all their differences unchanged. Take
\(B=\operatorname{diag}(b,-b,0)\) with \(b>\sup_{\sM}|H_0|\) and
set \(K_h=J(\cH h+B)\). This is an affine differential operator,
as allowed in~\cite[Section 6.1]{K}. Testing \(H_0+B\) on \(e_1\)
and \(-H_0-B\) on \(e_2\) gives the second of the two bounds
required in~\cite[(2.2)]{K},
\begin{align*}
 \mathcal L_W(K_{h_0}(p)-K_{h_0}(q))&\ge\tfrac34 c\,d(p,q),\\
 \mathcal L_W(\pm K_{h_0}(p))&\ge\tfrac34(b-|H_0(p)|)>0 .
\end{align*}
Proposition~2.1 of~\cite{K} now gives a smooth uniformly elliptic
operator \(G_4\) vanishing on \(K_{h_0}(\sM)\). Write
\(A=DG_4(K_{h_0}(p))\), with
\(\lambda_4 I_4\le A\le\Lambda_4 I_4\).
For a covector \((s,\zeta)\) at \(p=(t,\omega)\) set
\(\nu=s\omega+\zeta\), with \(\zeta\perp\omega\).
By \eqref{eq:block} the symbol of the linear part of \(K_h\)
is \(J(\nu\otimes\nu)\). The principal form of the linearization
of \(h\mapsto G_4(K_h)\) thus satisfies
\[
 \lambda_4(s^2+|\zeta|^2)
 \le A:J(\nu\otimes\nu)=(\nu,0)^TA(\nu,0)
 \le\Lambda_4(s^2+|\zeta|^2).
\]

Kim's Proposition~6.1 gives a smooth \(h_*\) arbitrarily close
to \(h_0\) in
\(C^{2,\alpha}\) and a uniformly elliptic rational \(F_*\) without
real poles, with \(F_*(0)=F_*(K_{h_*})=0\). Hence
\[
 F(X)=4F_*(JX),\qquad v=v_{h_*}+\tfrac12x^TBx,\qquad
 F(D^2v)=4F_*(K_{h_*})=0\quad(x\ne0).
\]
For \(P\ge0\), \(JP\ge0\) and \(\tr(JP)=\tr P\), so we can take
four times the ellipticity constants of \(F_*\) for \(F\). Set
\(v(0)=0\). Choose \(h_*\) so close to \(h_0\) in \(C^{2,\alpha}\)
that \(\norm{\cH(h_*-h_0)}_\infty<a/4\), with \(a\) as in
Section~\ref{sec:profile}. The estimates there and the period
bound \eqref{eq:periodgap} give a globally Lipschitz gradient
and exactly the scales in \eqref{eq:scales}. The added quadratic cancels from all Hessian
differences. Equation~\eqref{eq:scalingtest} excludes a quadratic
expansion, and Lemma~\ref{lem:point} gives the viscosity equation
at zero.

The formula at the end of the proof of
\cite[Proposition 6.1]{K} gives \(F(X)=\tr X+g(\Pi X)\), where
\[
 g(Y)=4q_*(\sigma(JY)),\qquad
 \sigma(Z)=\frac{(2Z,|Z|^2-1)}{1+|Z|^2}
\]
and \(q_*\) is a polynomial on the sphere. To check the decay, write
\(b(Z)=(1+|Z|^2)^{-1}\). Then \(\sigma=(2bZ,1-2b)\) and
\[
 Db=-2b^2 Z,\qquad D^2 b=8b^3 Z\otimes Z-2b^2 I .
\]
Thus \(\norm{D\sigma}=O(|Z|^{-2})\) and
\(\norm{D^2\sigma}=O(|Z|^{-3})\). The function \(g\) is bounded and
\[
 \norm{D^2g(Y)}
 \le C\big(\norm{D\sigma(JY)}^2+\norm{D^2\sigma(JY)}\big)
 =O(|Y|^{-3}).
\]
The argument of Appendix~\ref{app:transfer} now gives \(u\) with
\eqref{eq:main} and \eqref{eq:normal}. Morrey's theorem~\cite{Mor}
gives analyticity of \(u\) everywhere and of \(v\) off zero.
The estimates at the end of the proof of
Proposition~\ref{prop:transfer} bound the higher derivatives of \(u\).

\subsection{A holomorphic defining function for the same zero set}\label{app:hol}
Write the rational operator just obtained as \(F=P/Q\), where
\(Q\) is a power of \(1+|\Pi X|^2\), by the formula for \(\sigma\).
Multiply both \(P\) and \(Q\) by \(1+|X|^2\) and keep the same notation.
Now \(Q(X)\ge1+|X|^2\) on real matrices, even along the line
\(X=sI\). Extend the polynomials to complex symmetric matrices,
using \(Z:Z=\tr(Z^2)\) for the extension of \(|X|^2\). For \(a\ge1\)
put
\[
 \widetilde F_a(Z)=P(Z)\int_0^a e^{-sQ(Z)}\,\dd s
 =P(Z)\sum_{k=0}^{\infty}\frac{(-1)^k a^{k+1}Q(Z)^k}{(k+1)!}.
\]
The series converges locally uniformly, including at the complex
zeros of \(Q\). For real \(X\) we have
\begin{align*}
 \widetilde F_a(X)&=(1-e^{-aQ(X)})F(X),\\
 D\widetilde F_a(X)-DF(X)
 &=e^{-aQ(X)}\big(a F(X)DQ(X)-DF(X)\big).
\end{align*}
Let \(\lambda,\Lambda\) now denote the ellipticity constants of
\(F\). Since \(F(0)=0\) and \(|DF|\le\sqrt3\Lambda\), we have
\(|F(X)|\le\sqrt3\Lambda|X|\). The bound \(Q(X)\ge1+|X|^2\)
gives \(e^{-aQ(X)}\le e^{-a}e^{-|X|^2}\). Since \(DQ\) is polynomial,
for some \(m\) we obtain
\[
 \sup_X|D\widetilde F_a-DF|
 \le C(1+a)e^{-a}\sup_{r\ge0}(1+r)^m e^{-r^2}\longrightarrow0 .
\]
For large \(a\) this gives
\(\tfrac\lambda2 I\le D\widetilde F_a\le(\Lambda+\tfrac\lambda2)I\).
The positive factor preserves the signs in the viscosity tests,
so the same \(u,v\) solve both equations. But for \(s\ne0\),
\[
 \widetilde F_a(sI)=3s(1-e^{-a(1+3s^2)})\ne3s
                  =\widetilde F_a(0)+3s .
\]

In fact, the loss of the trace identity is unavoidable for this
zero set. Suppose \(H\) has the same real zero set as \(F\) and
\(H(X+sI)=H(X)+3s\). The line through \(X\) parallel to \(I\)
meets the zero set at \(X-F(X)I/3\). Thus
\[
 0=H\big(X-\tfrac13 F(X)I\big)=H(X)-F(X)
 \qquad(X\in\Sym(3)).
\]
The bounded rational function \(g\) cannot be constant. Otherwise
\(g(0)=0\) would give \(\Delta u=0\), and each bounded harmonic
function \(u_{ij}\) would be constant. Choose \(Y\in E\) with
\(g(Y)\ne g(0)\). On the line \(tY\) we have
\(H(tY)=F(tY)=g(tY)\) for real \(t\). Write \(g(tY)=p(t)/q(t)\)
in lowest terms. Since a polynomial bounded on \(\R\) is constant,
\(q\) has a complex root \(t_0\). If \(H\) were entire, the identity
theorem would give \(q(t)H(tY)=p(t)\) for all complex \(t\).
At \(t_0\) this contradicts \(p(t_0)\ne0\). This is why the Gaussian
construction in Section~\ref{sec:profile} must change the real
zero set to retain \eqref{eq:introtrace}.

\end{document}